\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[margin=29mm,top=27mm,bottom=27mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,fancyhdr,xcolor}
\usepackage{tikz}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{charcoal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={A stretched-exponential bound for four points on a line},
 pdfauthor={Mack Grenfell},pdfsubject={Version 2. Four slopes over prime fields. Contributor Mack Grenfell. Primarily AI-generated. No human verification, peer review or priority claimed.},
 linkcolor=charcoal,citecolor=charcoal,urlcolor=charcoal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{paper}{8pt}{8pt}{\itshape}{}{\color{charcoal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\rh}{\rho}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\sd}{\operatorname{sdim}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\ph}{\mathrm e_p}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\allowdisplaybreaks[1]
\makeatletter
\renewcommand\section{\@startsection{section}{1}{0pt}
  {-2.25ex plus -.5ex minus -.2ex}{1.1ex plus .2ex}
  {\normalfont\Large\bfseries\color{charcoal}}}
\renewcommand\subsection{\@startsection{subsection}{2}{0pt}
  {-1.95ex plus -.4ex minus -.2ex}{.85ex plus .2ex}
  {\normalfont\large\bfseries\color{charcoal}}}
\makeatother
\begin{document}
\setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries A stretched-exponential bound\\for four points on a line\par}
\vspace{9pt}
{\large Mack Grenfell\quad{\small\itshape Contributor}\hfill{\normalsize 22 December 2026 \quad v2}\par}
\endgroup\vspace{12pt}
\noindent
\begingroup\small\textbf{Abstract.}
Fix a prime $p\ge5$ and distinct $a_1,\ldots,a_4\in\F_p$.
A subset of $\F_p^n$ containing no copy $(x+a_i d)_{i=1}^4$ with $d\ne0$
has density at most $\exp\{-c_p(n/\log(2n))^{1/19}\}$.
We compare two quadratic cells by convolving a function on the first
with the exceptional shifts. The mean of a test on the second cell then
determines the moment order. Splitting off cosets rich in shifts bounds
the Fourier mass on each fibre of the restriction map. A short first
sample controls the entropy loss. We also count copies and allow prescribed
quadratics to be constant along the line.
\par\smallskip\noindent
\textit{AI disclosure.} The argument and text were developed primarily with AI.
Lean checks auxiliary inequalities.
No human mathematical verification, peer review or priority is claimed.\par\endgroup

\section{Four prescribed slopes}\label{intro}
Fix a prime $p\ge5$. All logarithms are natural unless a base is indicated.
Implicit constants may depend on $p$. The dimension $n$ is positive.

\begin{theorem}\label{main}
Let $a_1,\ldots,a_4\in\F_p$ be distinct and let $A\subseteq\F_p^n$ have
density $\alpha_0>0$. Put $t=2+\log(1/\alpha_0)$. If $A$ contains no configuration
$(x+a_i d)_{i=1}^4$ with $d\ne0$, then
\[
       n\le C_p t^{19}\log(2t),\qquad
       \alpha_0\le \exp\!\left[-c_p
                    \left(\frac{n}{\log(2n)}\right)^{1/19}\right].
\]
In particular the maximum size of a four-term progression-free set satisfies
\[
           r_4(\F_5^n)\le 5^n\exp\!\left[-c
                    \left(\frac{n}{\log(2n)}\right)^{1/19}\right].
\]
\end{theorem}

If $t\le n$, replace $\log(2t)$ by $\log(2n)$ in the dimension bound.
For $t>n$, use $n/\log(2n)\le 2t^{19}$. Absorb the additive two in
$t$ for large $n$. For bounded $n$, partition into parallel lines, each
missing at least one point. At $p=5$ take slopes $0,1,2,3$. Any four
points on a five-point line have this ordering, starting just after
the missing point.

\subsection*{Comparison with earlier bounds}
Green and Tao \cite{GT} obtained a power saving in the dimension for
four-term progressions. Prendiville \cite[Theorem 1.5]{Pr} obtained such
a saving for the same four slopes, after translating the first to zero.
We use his inverse theorem on quadratic level sets. We adapt the strategy
of testing products after translation and the sign coupling of OpenAI
\cite[Appendices C and D]{OA}. An affine map from an interval into $\F_p^n$
can send a nonzero step divisible by $p$ to zero.

Write the density bound as $\exp(-c_p s(n))$. Version 1 \cite{V1} gave
$n\ll_p t^{45/2}$. For the two scales in Figure~\ref{scales},
\[
 \frac{s_2(n)}{s_1(n)}
    =\left(\frac{n^{7/45}}{\log(2n)}\right)^{1/19}\longrightarrow\infty.
\]
Both scales are sublinear. A size bound $(p-\eps_p)^n$ stays open here.
The exponential bounds of \cite{Flats} require the set itself to be
described by a particular system of equations.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.071cm,y=.57cm,font=\small]
  \foreach \y in {2,4,6} {
    \draw[black!18,line width=.35pt] (0,\y)--(120,\y);
    \node[left] at (0,\y) {\y};
  }
  \draw[slate,line width=.45pt] (0,6.3)--(0,0)--(120,0);
  \node[left] at (0,0) {0};
  \foreach \x in {0,30,60,90,120} {
    \draw[slate] (\x,0)--(\x,-.10);
    \node[below] at (\x,-.10) {\x};
  }
  \node[anchor=west] at (0,6.82) {$\log s(n)$};
  \node[anchor=west] at (125,0) {$\log n$};
  \draw[black,line width=1.1pt] plot[domain=0:120,samples=241]
    (\x,{(\x-ln(\x+ln(2)))/19});
  \draw[slate,line width=.8pt,dash pattern=on 3.6pt off 2.2pt]
    (0,0)--(120,{240/45});
  \fill (120,{(120-ln(120+ln(2)))/19}) circle (1.65pt);
  \draw[slate,fill=white,line width=.8pt] (120,{240/45}) circle (1.65pt);
  \node[anchor=west] at (125,6.22) {$s_2(n)=(n/\log(2n))^{1/19}$};
  \node[anchor=west,text=slate] at (125,5.12) {$s_1(n)=n^{2/45}$};
\end{tikzpicture}
\caption{The exponent in version 2 (solid) and version 1 (dashed).
Both axes use natural logarithms. The constants $c_p$ can differ, so
the curves give no numerical density threshold.}\label{scales}
\end{figure}

\subsection*{How the proof works}
A quadratic cell containing three distinct points of a line contains the whole line. The line count
therefore uses three constraints per equation. Two applications of
H\"older lead to a doubled grid. Conditioning on one family of shifts
reduces its count to moments of autocorrelations.

Sections~\ref{budget}--\ref{first} give the increment budget and turn
a large moment into a positive test. This test may depend on the shifts.
Sections~\ref{compare}--\ref{smooth} compare two cells for a fixed set of
exceptional shifts. Sections~\ref{detect}--\ref{shift} recover the important
characters of the test from two fixed lists of phases and apply the
comparison simultaneously to all tests. Sections~\ref{grid}--\ref{line}
close the argument by counting. Section~\ref{consequences} treats
prescribed quadratics and counts ordered copies.

\subsection*{Conventions}
Averages are uniform unless specified. Put $\ph(s)=\exp(2\pi i s/p)$,
\[
 \widehat F(\xi)=\E_x F(x)\ph(-\xi(x)),\;
 (F*G)(z)=\E_x F(x)G(z-x),\;
 (F\circ G)(z)=\E_x F(x)G(x+z).
\]
Write $\sd F=\dim\Span(\supp\widehat F)$ and
$\|\widehat F\|_1=\sum_\xi|\widehat F(\xi)|$. For a set $E$ of positive density $\beta$ let $\mu_E=1_E/\beta$. We use affine coordinates on sections. A translation preserves Fourier magnitudes. Restricting to an affine subspace can only decrease spectral dimension and Fourier $\ell^1$ norm, by grouping characters. Composition with an affine projection onto the section extends any test there, preserving both quantities.

Write a system of affine quadratics as $P=Q+\ell+c$ in decreasing degrees. Put $B_Q(x,y)=Q(x+y)-Q(x)-Q(y)$. A cell $C=\{P=0\}$ of length $D$ has rank $R$ equal to the minimum rank of $B_{\lambda\cdot Q}$ for $0\ne\lambda\in\F_p^D$, with $R=\infty$ for an empty list. Restricting to codimension $h$ costs at most $2h$ in rank. The normalized weight $\nu=p^D1_C$ satisfies
\begin{equation}\label{gauss}
 \|\widehat{\nu-1}\|_\infty\le p^{D-R/2}.
\end{equation}
Indeed, a quadratic phase of rank $r$ has mean of modulus at most $p^{-r/2}$ by squaring and differencing. Expand the cell in phases. The mean of $\nu$ on any affine subspace differs from one by at most $p^{D+h-R/2}$ for codimension $h$. We also use the bilinear estimate
\[
 |\E_{x,y} f(x)g(y)\ph(B(x,y))|
 \le p^{-\rk B/2}\|f\|_2\|g\|_2,
\]
which follows by Cauchy--Schwarz and Parseval, counting the fibres of $y\mapsto B(\cdot,y)$.

We will also use a weighted form of Bessel's inequality. For a list $\mathcal T$
of distinct characters with $|\mathcal T|p^{D-R/2}\le1$,
\begin{equation}\label{gram}
       \sum_{\xi\in\mathcal T}|\widehat{\nu h}(\xi)|^2\le2\E\nu|h|^2 .
\end{equation}
By \eqref{gauss} the Gram matrix in weight $\nu$ differs from the
identity by a Hermitian matrix with absolute row sums at most one.
The result follows by duality.

\section{The increment and its cost}\label{budget}
Work in an affine space of dimension $N$ in the original space. Put
\[
 \rh=p^D,\quad \nu=\rh1_C,\quad
 \alpha=|A\cap C|/|C|,\quad \mu=1_{A\cap C}/\alpha,\quad L_t=\log(2t).
\]
The density parameter $t$ stays fixed. We identify the section with its direction by choosing an origin. We maintain
\begin{equation}\label{invariant}
 \alpha\ge\alpha_0,\qquad D\le C_D t^7 L_t,\qquad N,R\ge C_* t^{12}.
\end{equation}
Use the finitely many even orders $q\asymp t$ of Section~\ref{line}.
For each $q$ use a bottom level with $b=1$ and separate dyadic levels
$b=1,2,4,\ldots\le2q$. Subscripts suppress $q$ and the distinction
between the two levels with $b=1$. Define
\begin{align*}
 r_b&=\max\{1,\min(\sqrt b,\sqrt{t/b},L_t)\},&
 l_b&=\lceil b r_b\rceil,\\
 M_b&=\lceil C_M t^6 b r_b\rceil,&
 \lambda_b&=\begin{cases}1&\text{at the bottom},\\
                    e^{tb/(8q)}&\text{otherwise}.\end{cases}
\end{align*}
We have $r_b\le\min(b,L_t)$ and $b r_b\ll t$, including $b>t$.
Also $\sum_b 1/r_b=O(1)$. Indeed for $b\le t$ bound $1/r_b$ by
$b^{-1/2}+(b/t)^{1/2}+1/L_t$. The first two sums are geometric,
and there are $O(L_t)$ terms. There are only $O(1)$ levels above $t$.

Put $g_0=1+\xi$ for a small fixed $\xi>0$ and
$J_b=\lceil C_J t^{18} L_t b\rceil$.
\begin{proposition}\label{inc}
Under \eqref{invariant}, if $A\cap C$ contains no nonconstant copy, then
at some level a set $S$ specified by at most $M_b$ new quadratic and
$J_b$ affine linear equations satisfies
\begin{equation}\label{gain}
                     \E\nu(\mu-g_0\lambda_b)1_S>e^{-J_b}.
\end{equation}
\end{proposition}

\begin{proof}[Deduction of Theorem~\ref{main}]
Start with the empty list. Intersect with $S$ and pass to its affine
section. By \eqref{gain} the intersection with $C$ is nonempty and the
new relative density exceeds $g_0\lambda_b\alpha$. Whenever some nonzero
combination of the current quadratics has rank below $C_* t^{12}$,
place it first by row operations. It is determined by at most
$C_*t^{12}+1$ linear coordinates, using a basis of its row space and
the linear part. Split along them, choose a nonempty part of the cell
with no lower relative density, and drop that equation. Repeat until
rank is restored. All retained points satisfy the original equations.

Each increment raises log density by at least $c b$, also at the bottom,
since $q/t$ is bounded and $g_0>1$. The total log gain cannot exceed
$\log(1/\alpha_0)$, so $\sum b\ll t$, even including one prospective step since $b=O(t)$.
It follows that
\[
 \sum M_b\ll t^6 L_t\sum b\ll t^7 L_t,\qquad
 \sum J_b\ll t^{18} L_t\sum b\ll t^{19} L_t .
\]
Each discarded equation is paid for once. Restoring rank therefore costs
$O(t^{12}t^7 L_t)$ further dimensions. For $n$ larger than a sufficiently
large multiple of $t^{19}L_t$, \eqref{invariant} persists. Iteration
would force density above one.
\end{proof}

Fix the tolerances and the ratios $q/t$ first, then $C_M$ and $C_D$ in
this order. The bounds on the test in Section~\ref{first} are independent
of $C_D$. Choose the shift parameters of Section~\ref{shift} and the
local constants in the comparison before $C_*,C_J$, and the overall
dimension constant last. The rank required of the old list places no
condition on the new equations.

\section{Selection and translation}\label{walk}
We record two elementary tools. The rule of repeating selection when the mean rises is adapted from Raghavan \cite[Lemma 3.3]{Ra}. We use the common translation distribution of Fei \cite[Definition 2.3]{Fe}, with an entropy estimate suited to relative densities.

\begin{lemma}\label{select}
Let $0\le H\le B$, $B\ge1$, $A_H=H\circ H$, and $C_0$ be nonempty. For an integer $j\ge1$ put $\sigma=(\E_{x,y\in C_0} A_H(x-y)^j)^{1/j}\ge1$. Given $0<\eta<1/10$, consider $s=\lceil C_\eta j\rceil$ independent shifts $v_i$. There is a choice of shifts and a subset $E\subseteq C_0$ on which every $H(x+v_i)>0$ such that
\[
 \frac{|E|}{|C_0|}\ge \tfrac12 B^{-s},\qquad
 \Pr_{x,y\in E}(A_H(x-y)\ge(1-\eta)\sigma)\ge1-\eta .
\]
One may exclude any set of shift tuples of probability at most $B^{-2s}/4$.
\end{lemma}
\begin{proof}
Include each $x$ independently with probability $\prod_{i=1}^s\bigl(H(x+v_i)/B\bigr)$ given the shifts. The expected squared relative density is at least $B^{-2s}\sigma^s$ by power means. The expected mass of bad ordered pairs divided by $|C_0|^2$ is at most $B^{-2s}((1-\eta)\sigma)^s$. On the diagonal independent inclusion would underestimate the first quantity, and $A_H$ is maximal at zero. Subtract $\eta^{-1}$ times the bad mass from the squared density. Take $(1-\eta)^s<\eta/4$ and discard the excluded tuples. Some remaining outcome has score at least $B^{-2s}/2$.
\end{proof}

\step{A translation walk}
Let $E_1,E_2$ be subsets of two translates of $V$, of relative densities $\beta_1,\beta_2$. Take $Y$ uniform in $E_1^m$ and resample $Y'$ independently conditional on $(Y_i-Y_1)_{i>1}$. Each displacement $U=Y'_i-Y_i$ is the same vector in $V$. Its law $\pi$ has Fourier transform in $[0,1]$ by conditional independence, using expectations of characters for probability transforms. Indeed each coefficient is the average over difference lists of the squared modulus of a conditional character mean. Starting at $Z_0$ uniform on $E_2$, use fresh independent tuples at each step to form $Z_{j+1}=Z_j+U_j$.
For a set $K$ of differences write $\phi(z)=\Pr_{x\in E_1}(z-x\in K)$. For $l$ steps,
\begin{equation}\label{walkerror}
 |\E\phi(Z_l)-\E\phi(Z_0)|\le
 \sqrt{\frac{l}{2m}\sum_{j<l}I(Z_{j+1};Y'_j)},\qquad
 \sum_{j<l}I(Z_{j+1};Y'_j)\le\log(1/\beta_2).
\end{equation}
Here $Y'_j$ denotes the whole resampled tuple at time $j$, and $I$ denotes mutual information in nats. For tuples of different
sizes we will use the one-step bound before summation. Indeed,
\[
 \frac1m\sum_i1_K(Z_j-Y_i)=\frac1m\sum_i1_K(Z_{j+1}-Y'_i).
\]
Under the product of the two marginals on the right, the sample mean minus $\phi(Z_{j+1})$ has exponential moment at parameter $u$ at most $e^{u^2/(8m)}$ by Hoeffding's inequality conditional on the position. For joint law $P$ and product $Q$, Jensen gives $u\E_P f\le D(P\Vert Q)+\log\E_Q e^{uf}$. Optimizing for both signs shows that restoring independence changes the mean by at most $\sqrt{I(Z_{j+1};Y'_j)/(2m)}$. Sum and use Cauchy--Schwarz. The second bound follows by telescoping, since conditioning further on $Y_j$ gives
$H(Z_{j+1}\mid Y'_j)\ge H(Z_j)$ for Shannon entropy $H$.

Let $W$ be the span of the characters of $V$ with $\widehat\pi\ge1/2$. Then
\begin{equation}\label{walkdim}
                      \dim W\ll_p m\log(1/\beta_1).
\end{equation}
In fact each list of differences with $h$ possible first entries contributes at most $h/|E_1|^m$ times $1/h$ to the probability of any fixed displacement. There are at most $|V|^{m-1}$ lists, so the density relative to uniform is at most $\beta_1^{-m}$. More generally a density at most $e^r$ allows only $O_p(r)$ independent characters with real expectation at least $1/3$. Each field-valued output loses a fixed positive amount of entropy relative to uniform by compactness. The joint deficit is at most $r$ by counting fibres, so subadditivity gives the assertion.

\step{Autocorrelation consequence}
Suppose $H\ge0$, $\sigma\ge1$, $j\ge1$ is integral, $E_1=E_2=E$, and at least $1-\eta$ of its differences satisfy $A_H\ge(1-\eta)\sigma$, while their mean of $A_H$ is at most $2^j\sigma$. Take $l=j+\lceil\log_2(1/\eta)\rceil$ and $m$ large enough to make the first bound in \eqref{walkerror} at most $\eta$. With an independent uniform $x\in E$ we have $\E A_H(Z_l-x)\ge(1-3\eta)\sigma$. Expanding in ambient Fourier characters, all terms are nonnegative and the walk multiplier is $\widehat\pi(\xi|_V)^l$. The terms outside $W$ after restriction cost at most $2^{-l}2^j\sigma$. Dropping the remaining multipliers gives
\begin{equation}\label{energy}
 \sum_{\xi:\,\xi|_V\in W}|\widehat H(\xi)|^2|\widehat{\mu_E}(\xi)|^2
 \ge (1-4\eta)\sigma .
\end{equation}

\section{A positive test on one cell}\label{first}
Both bounds on the test below must be independent of the length of the old list. The last quadratic cell left on a section will be removed from the entropy cost by a collision estimate.

\begin{lemma}\label{positive}
Use the parameters of Section~\ref{budget} on a cell of length $D$, possibly after a restriction of codimension $O(Dq)$. For any fixed $\delta>0$, if $0\le F\le e^{qt}\nu$ and $\|F\circ F\|_q>1+\delta$, some level has a test $0\le U_0\le1$ with
\begin{align}
 \sd U_0&\le M_b,\qquad \|\widehat U_0\|_1\le e^{O(t^3)},\nonumber\\
 \E(F-\lambda_b^{2q}\nu)U_0&>c_\delta e^{-qt}.\label{pos}
\end{align}
It suffices that the rank after restriction is at least a sufficiently large multiple of $Dq+t^{10}+(1+D+t^3)t^4$. The constants in the test bounds are independent of $C_D$.
\end{lemma}

\begin{proof}
Write $R$ for the rank here, $u=qt$, $A_F=F\circ F$, and take $l_b$ as in Section~\ref{budget}. Fix a small $\eta$ in terms of $\delta$.

\step{Repetitions}
Start with the whole space, $\sigma=\|A_F\|_q$ and $j=q$ in Lemma~\ref{select}, with cap $B=\rh e^u$. At each call use the incoming $\sigma$ to choose the bottom level when $\log\sigma<t$, and otherwise the dyadic level with $tb\le\log\sigma<2tb$. Repeat if and only if the mean of $A_F$ on the new differences exceeds $2^{l_b}\sigma$. On repetition use the new set as domain, its mean as $\sigma$ and $j=1$.

Keep all $r$ shifts chosen so far, including those from earlier calls. We will have $r\le C_1t$ and ambient density
\begin{equation}\label{selected}
                         \beta\ge p^{-Dr}e^{-C_2t^3}
\end{equation}
for the selected set. Indeed, outside a proportion $\le p^{D-R}$ of differences $h$, the $D$ linear forms $B_Q(h,\cdot)$ are independent. This follows by taking a union over nonzero labels. There $\nu\circ\nu(h)\le1+p^{2D-R/2}$ by \eqref{gauss} on the affine section $P(x+h)-P(x)=0$. Everywhere the bound $2\rh$ suffices. Put $\Delta=p^{2D-R/2}$. Using $F\le e^u\nu$ gives
\[
 e^{-2qu}\|A_F\|_q^q\le(1+\Delta)^q+(2\rh)^q p^{D-R}.
\]
For a selected set of density $\beta$, each difference has probability
at most $1/\beta$ times its uniform probability. The mean of $e^{-2u}A_F$
on selected differences is thus at most $1+\Delta+2\rh p^{D-R}/\beta$.
By \eqref{selected} and the rank assumption, every incoming
$\log\sigma$ is at most $2u+1/10$. Hence $b\le2q$ by integrality.

Each level has $O(1+tb/l_b)$ visits, since a repetition gains at least $l_b\log 2$ in log mean. Since $l_b\ge b r_b$ and $\sum_b1/r_b=O(1)$, this gives $O(t)$ calls. The first costs $O(q)$ shifts and each further call costs $O(1)$. Choose $C_1 t$ larger than the resulting shift count including a prospective call. Up to this cutoff Lemma~\ref{select} gives \eqref{selected} with fixed $C_2$, and the rank assumption ensures the mean ceiling. So the cutoff cannot be reached.

\step{Exclusions}
Set
\[
 \tau=e^{-C_3t^3},\quad \tau_0=e^{-C_4(Dq+t^3)},\quad
 S_\theta=\{\xi:|\widehat F(\xi)|\ge\theta\}\cup\{0\}.
\]
Choose $C_3$ large after $C_2$ and $C_4$ larger. Write $S=S_\tau$, $S_0=S_{\tau_0}$. Parseval gives $\log(2+|S_0|)=O(Dq+t^3)$, so \eqref{gram} applies to $S_0$ and yields $\log(2+|S|)=O(t^3)$ using $F=\nu h$, $|h|\le e^u$.

Require the $D(r-1)$ difference normals $B_Q(v_i-v_1,\cdot)$ to be independent and their span $\mathcal N$ to avoid all nonzero differences in $S_0-S_0$ and all nonzero linear combinations of at most $1+\max_b M_b$ members of $S$. There are $\exp(O(Dq+t^{10}))$ forbidden vectors. Given good past shifts, a failure requires a combination involving a new row with a nonzero coefficient, apart from the reference shift $v_1$ which can be fixed first. For each of at most $p^{Dr}$ label choices and each forbidden vector or zero this has probability at most $p^{-R}$. This fits the exclusion allowance in Lemma~\ref{select} since $s=O(t)$. The rank constant is chosen after the dimension constant $C_M$ below. Thus each call can impose the exclusions conditional on the shifts retained in earlier calls.

\step{Relative walk}
The final set $E$ lies in an affine section with direction $V=\mathcal N^\perp$, by subtracting the translated equations. It has density $\beta_V\ge p^{-D}e^{-C_2t^3}$ there. One translated system remains on $V$ with weight $\nu_*$ and rank at least $R_*=R-2D(r-1)$. Write $\mu_{E,V}$ for the normalized set density there. With $a=1+C_2t^3$, we have $\mu_{E,V}\le e^a\nu_*$. Its Fourier magnitudes agree with those of $\mu_E$ at every lift. As above, except on a proportion at most $p^{D-R_*}$ of $V$,
\[
          (\mu_{E,V}\circ\mu_{E,V})(y)\le2e^{2a}.
\]
Everywhere the bound $\beta_V^{-1}$ holds.

Use the walk in Section~\ref{walk} with $E_1=E_2=E$, $l=l_b+\lceil\log_2(1/\eta)\rceil$ and $m=\lceil C_\eta la\rceil$. Our rank guarantees $R_*\ge C'_\eta(1+D+a)(1+m)$ since $l=O(t)$. Let $N_0=|V|$ and $h_0$ be the fibre size of the difference list of $Y$. Counting the lists gives
$\E(1/h_0)\le N_0^{-1}\beta_V^{-m}$.
With probability at least $0.99$ we have $h_0\ge N_0\beta_V^m/100$. The probability of displacement $y$ together with this event is at most
\[
 \frac{100}{N_0\beta_V^m}\Pr_{Y\in E^m}(Y_i+y\in E\ \forall i)
 =\frac{100}{N_0}(\mu_{E,V}\circ\mu_{E,V})(y)^m.
\]
On exceptional $y$ the total is at most $100p^{D-R_*}\beta_V^{-m}<0.01$. On conditioning on both good events the law has relative density $\le e^{O(ma)}$ and each character of original expectation at least $1/2$ retains real expectation at least $1/3$. The entropy argument of \eqref{walkdim} gives $\dim W\ll ma$. We keep the original walk law for the walk itself.

\newpage
\noindent For the first step, given $Y'$, the displacement is uniform on a translate of a reflected fibre of size $h_0$. The conditional collision probability of $Z_1$, multiplied by $N_0$, equals
\[
 \E_{U,\widetilde U\mid Y'}(\mu_{E,V}\circ\mu_{E,V})(U-\widetilde U)
 \le 2e^{2a}+\beta_V^{-1} N_0p^{D-R_*}/h_0
\]
for independent conditional draws. The expected second term is at most $p^{D-R_*}\beta_V^{-m-1}\le1$. Shannon entropy dominates negative log collision probability. Jensen therefore gives $H(Z_1\mid Y'_0)\ge \log N_0-O(a)$. As in \eqref{walkerror}, the sum of the $l$ mutual informations is
at most $H(Z_l)-H(Z_1\mid Y'_0)\ll a$. Thus the error is at most
$\eta$ for large $C_\eta$. Formula~\eqref{energy} applies with $j=l_b$ and $\dim W\le C_5 l_b t^6\le M_b$ after increasing $C_M$.

\step{Returning to the ambient space}
Restriction is injective on $S_0$ by the exclusions. The Gram estimate on $\nu_*$ applied to $\mu_{E,V}=\nu_* h$, $0\le h\le e^a$, bounds $\sum_{\xi\in S_0}|\widehat{\mu_E}(\xi)|^2$ by $2e^a$. The losses in \eqref{energy} from $S_0\setminus S$ and from outside $S_0$ are at most $2e^a\tau^2$ and $\tau_0^2/\beta$, respectively, together at most $\eta$.

Let $W_1$ be the ambient span of members of $S$ restricting into $W$. The short-sum exclusion gives $\dim W_1\le\dim W$, since otherwise $\dim W+1$ independent generators would become dependent. Restriction is injective on $W_1$ by the same exclusion. Put
\[
                   Z=F*(\mu_E\circ\mu_E)*\mu_{W_1^\perp}.
\]
Then $\E Z=\E F$ and $\E FZ\ge(1-5\eta)\sigma$ by Parseval. The Gram estimate on $\nu_*$ for the at most $p^{M_b}$ restricted characters gives $\|\widehat Z\|_1\le 2e^a\E F$. By \eqref{gauss} every coset of $W_1^\perp$ has mean of $\nu$ at most two. Thus $0\le Z\le2e^u$ and
$|\E\nu Z-\E F|\le 2p^{D-R/2}e^a\E F$.

Choose $\eta$ so small that $(1-5\eta)(1+\delta)>1+c_0$ for some $c_0>0$. At the bottom use $U_0=1$ if $\E F>1+c_0/2$, otherwise $U_0=Z/(2e^u)$. At a dyadic level use $1$ if $\E F>e^{tb/2}$ and $Z/(2e^u)$ otherwise. In the latter case the unscaled score is at least
$(1-5\eta)e^{tb}-e^{3tb/4}-\eta$, uniformly positive since $tb\ge2$, with the error made small by the rank constant. These choices give \eqref{pos}.
\end{proof}

\section{A comparison using the exceptional shifts}\label{compare}
We use local parameters in this section and the next. A set of shifts
can have density as small as $e^{-O(P)}$, whereas a multiplier on the
second cell only matters down to mean $e^{-O(T)}$. Taking the moment
in the second variable lets us use order $O(T/b)$ even when $P\gg T$.

\begin{lemma}\label{pair}
Fix $\kappa>0$. There are constants $C_k,C_K$ depending only on
$p,\kappa$ with the following property. Let $B,C'$ be cells in a vector space $G$ over $\F_p$, each defined by
at most $d$ quadratic equations, with at most $h$ additional affine
equations in total. The lists can be unrelated. Let
\[
 \Omega=\{(x,z)\in G^2:x\in B,\ z\in C',\ z-x\in Y\}
\]
for any $Y\subseteq G$. Suppose $2\le t\le T$, $1\le b\le T$,
$P\ge T+d$, $0\le f_*\le e^t$, $0\le H\le1$ and
$\Lambda\ge e^{\kappa b}$. Put
\begin{equation}\label{localcost}
 k=\lceil C_k T/b\rceil,\quad a=tk,\quad w=Pk,\quad
 K=\lceil C_K(1+h+dw+a^2 w)\rceil.
\end{equation}
If for every affine subspace $V\subseteq G$ with $\codim V\le K$ we have
\begin{equation}\label{hyp}
                    \E1_B(f_*-1)1_V\le e^{-K},
\end{equation}
then
\begin{equation}\label{comp}
 \E_{x,z}1_\Omega(x,z)(f_*(x)-\Lambda)H(z)
 \le e^{-4T}\Pr(\Omega)+e^{-4P}.
\end{equation}
\end{lemma}

\clearpage
\step{Rank of a family of forms}
For a list of length $d_i$ with homogeneous part $Q$ write
\[
 r(S)=\dim\sum_{\lambda\in S}\operatorname{row}(B_{\lambda\cdot Q}),
                 \qquad S\le\F_p^{d_i}.
\]
For a basis $\lambda_1,\ldots,\lambda_j$ of $S$ this is the rank of the
map $u\mapsto(B_{\lambda_i\cdot Q}(u,\cdot))_{i=1}^j$, by symmetry.
We say the list satisfies the rank condition if
\begin{equation}\label{strong}
              r(S)\ge C_R w\dim S\quad\text{for all }S\ne0.
\end{equation}
An empty list satisfies it automatically.

\begin{proof}[Proof of Lemma~\ref{pair}, using Lemma~\ref{smoothlemma} below]
Take $C_k\ge\max(2,80/\kappa)$, so $a\ge4$. Fix small positive
$\eta,\eps_0$ with $(1-6\eta)e^{\kappa/3}>1+3\eps_0$,
reducing $\eps_0$ further if needed. Put $s=\lceil C_s k\rceil$ with
$C_s$ as in Section~\ref{smooth}. The rank constant $C_R$ is chosen
after the sampling constants there, and $C_K$ last.

\step{Boxes}
A box is a pair of parallel affine spaces for $x,z$ with a remaining
set of shifts in their difference coset. If $\gamma$ is its area
relative to $G^2$ and $v$ the relative density of remaining shifts,
put $\Phi=\gamma\sqrt v$. A pair is represented only if its difference
is still available. Splitting both spaces along common linear forms
cannot increase the sum of potentials, by concavity, since the
unrestricted difference is uniform in its coset. Discard empty pieces.
Split first along all initial affine forms and reject failed boxes.

Restore \eqref{strong} on both lists. If it fails on one list for a space
of dimension $j$, put those $j$ combinations first by a change of
basis. Split both variables along a basis of the sum of their row
spaces and along their linear parts. At most $(C_R w+1)j$ forms
suffice. Translation by a vector killing the row coordinates
leaves the quadratic parts unchanged, since the vector lies in each
radical. The linear parts are fixed as well.
Drop them from that list and reject failures. Repeat after any further
splits. At most $2d$ equations can be dropped on a path, so this costs
$O(dw)$ in codimension in total.

\step{Shift concentration}
In a restored box suppose some subcoset of relative codimension at most
$ds$ has remaining density $v'\ge e^a v$. Let $\beta$ be its relative
size. Split both spaces into cosets of its direction and take the pairs
giving that difference coset. Their areas sum to $\gamma\beta$ and
each has shift density $v'$. Charge $a$ to each such child. Keep an
uncharged remainder in the original box, removing the chosen coset
from its available shifts without renormalizing the box. Its potential drops by
\[
 \gamma(\sqrt v-\sqrt{v-\beta v'})
 \ge \gamma\beta v'/(2\sqrt v)
 \ge e^{a/4}\gamma\beta\sqrt{v'} .
\]
The last inequality uses $e^{a/4}\ge2$. This pays for all charged children.
The represented pair domains stay disjoint even when boxes overlap. If $J$ is the charge along a
path, the sum of $e^{J/4}\Phi$ over leaves is at most one.

Before any split stop a path if $J\ge32P$ or $v<e^{-12P}$. The number
of charged splits on a path is at most $1+32P/a$, costing
$O((1+P/a)dk)=O(dw)$ in codimension. Each uncharged remainder loses
at least one available shift, which also gives termination. The potential bound applies to this finite tree. The two
stopping rules cost in total at most
\[
                  e^{t-8P}+e^{t-6P}\le e^{-4P}
\]
in \eqref{comp}. Indeed the positive contribution is at most
$e^t\gamma v\le e^t\Phi$, and at most $e^{t-6P}\Phi$ in the second case.

\newpage
\noindent Every surviving box has common codimension $h_0\le h+O(dw)$, both
lists satisfy \eqref{strong}, and $v\ge e^{-12P}$. Translate both
spaces onto their common direction and translate the remaining shifts
accordingly. Reuse $Y$ for that set and write $U=\mu_Y$. We have
\begin{equation}\label{spread}
       \E_{x\in L} U(x)\le e^a\quad\text{on every affine subspace }L
                                \text{ of codimension at most }ds .
\end{equation}

\step{Removing the second weight}
All averages now use box coordinates. Let $\nu_i$ be the remaining cell
indicators multiplied by $p^{d_i}$, where $d_i\le d$ are the current
lengths. Set $F=\nu_1 f_*$ and $A=F*U$. By \eqref{hyp} on the first
box section and \eqref{gauss},
\[
              \E F\le\E\nu_1+p^{h_0+d_1}e^{-K}\le1+\eps_0 .
\]
For $W=1,H$ we have
\begin{equation}\label{marginal}
 \left|\E\nu_2 W(\nu_1*U)-\E\nu_2 W\right|
             \le\eps_0 e^{-50T}.
\end{equation}
Indeed apply \eqref{gauss} to $\nu_1-1$, then use
$\|\widehat U\|_2\|\widehat{\nu_2 W}\|_2\le e^{6P}p^d$ by Parseval.
Also $|\E\nu_2-1|\le\eps_0 e^{-50T}$.
The box contribution and its represented $\Omega$-mass have the common
factor $\gamma v p^{-d_1-d_2}$. After division by it they are
\[
 \E\nu_2 H A-\Lambda\E\nu_2 H(\nu_1*U)
       \quad\text{and}\quad \E\nu_2(\nu_1*U),
\]
respectively. If $u=\E\nu_2 H<e^{-20T}$, the first expression is at most
$e^t(u+\eps_0 e^{-50T})$ by \eqref{marginal}. This is at most $e^{-4T}$
times the second expression.

Otherwise, if $(\E\nu_2 A^k)^{1/k}\le e^{\kappa b/2}$, H\"older gives
\[
 \E\nu_2 H A\le e^{\kappa b/2} u^{1-1/k}
       \le e^{3\kappa b/4}u
       \le \Lambda\E\nu_2 H(\nu_1*U).
\]
Indeed $20T/k\le\kappa b/4$, and by \eqref{marginal} the last
average is at least $(1-\eps_0 e^{-30T})u\ge e^{-\kappa b/4}u$.
This uses only the lower bound on $\Lambda$.

In the remaining case we claim
\begin{equation}\label{bigmoment}
                    \sigma=\|A\|_k>e^{\kappa b/3}.
\end{equation}
In fact $\|\widehat A\|_1\le\|F\|_2\|U\|_2\le p^d e^{t+6P}$. Since
the Fourier norm is submultiplicative under pointwise products,
\[
 |\E(\nu_2-1)A^k|
 \le p^{d-C_R w/2}(p^d e^{t+6P})^k<\eps_0 .
\]
Here $P\ge T+d$ and $w=Pk$. For large $C_R$ the error is smaller than
$e^{\kappa bk/2}-e^{\kappa bk/3}$, proving \eqref{bigmoment}.

Apply Lemma~\ref{smoothlemma} to obtain a nonnegative test $Z$ in the
reflected first coordinate. With $\check g(u)=g(-u)$ it gives
\[
 \E\check F Z\ge(1-6\eta)\sigma>1+3\eps_0,\qquad
 \E\check\nu_1 Z\le1+\eps_0.
\]
But $\check Z$ is constant on the cosets of a space of codimension
$r\ll a^2 w$ in the box. Pull these cosets back to the original
first variable. On each, \eqref{hyp} applies since $h_0+r\le K$.
Summing with the nonnegative test values gives
\[
 \E(\check F-\check\nu_1)Z
       \le p^{h_0+d_1+r}e^{12P-K}\le\eps_0,
\]
a contradiction. The remaining boxes contribute at most $e^{-4T}$
times their represented mass, proving \eqref{comp}.
\end{proof}

\clearpage
\section{Fourier fibres and the first sample}\label{smooth}
The second cell has disappeared. The remaining obstruction to using a
short walk is that the selected sets can occupy very small cosets.
We estimate a whole fibre of the character restriction map at a time.

\begin{lemma}\label{smoothlemma}
In the box notation of Section~\ref{compare}, assume \eqref{strong}
for the first system, \eqref{spread}, $v\ge e^{-12P}$,
$\E F\le 1+\eps_0\le2$ and \eqref{bigmoment}. For $0<\eta<1/10$, $\eps_0>0$
and sufficiently large $C_s,C_R$ there is a test with
\[
 0\le Z\le e^{12P},\qquad \E Z=1,\qquad \sd Z\ll a^2 w,
 \qquad \|\widehat Z\|_1\le e^{O(w)}
\]
such that $\E\check F Z\ge(1-6\eta)\sigma$ and
$|\E\check\nu_1 Z-1|\le\eps_0$.
\end{lemma}
\begin{proof}
Put $H_1=\check F$, $H_2=U$, so $A=H_1\circ H_2$.
All ambient transforms in this proof are on the box direction.

\step{Two selected sets}
Choose $s=\lceil C_s k\rceil\ge k$ independent uniform shifts
$v_1,\ldots,v_s$. Given them, choose $E_1,E_2$ by independent trials
for each set and each point $x$, with probabilities
\[
 \prod_{j=1}^s\left(\frac{H_i(x+v_j)}{B_i}\right),\qquad
                    B_1=p^{d_1}e^t,\quad B_2=e^{12P}.
\]
Let $X_i$ be $B_i^s$ times the ambient density of $E_i$.
Then $\E X_i=(\E H_i)^s\le2^s$. Even when $x=y$ the two trials
use independent coins. Thus
\[
 \E X_1 X_2=\E_{x,y}\big(\E_v H_1(x+v)H_2(y+v)\big)^s
          =\E A^s\ge\sigma^s .
\] The expected part of this product on pairs
with $A(y-x)<(1-\eta)\sigma$ is at most $((1-\eta)\sigma)^s$.
The part where either $X_i<e^{-3s}$ costs at most $2e^{-3s}2^s$ in
expectation, by the mean of the other factor.

Write $Q$ for the homogeneous part of the reflected first system.
Exclude dependence of the $d_1(s-1)$ normals
$B_Q(v_j-v_1,\cdot)$ for $j>1$. In a nonzero relation fix all shifts
except a contributing $v_j$ with $j>1$. By \eqref{strong} the
conditional probability is at most $p^{-C_R w}$. The cost to the
expected product is at most
\[
                  p^{d_1s-C_R w}(B_1B_2)^s<1/8,
\]
since $s=O(k)$ and $w=Pk$. Subtract $\eta^{-1}$ times the bad pair
mass and omit both exceptional events. For large $C_s$, then large
$C_R$, the expected score is positive. Thus we can fix independent
normals and sets with $X_i\ge e^{-3s}$ and bad fraction at most $\eta$.

Subtracting the translated equations places $E_1$ on a coset of a space
$V$ of codimension $j_0=d_1(s-1)$, with one translated system left on
that coset. In its affine coordinates write $\nu_*$ for the weight,
$\beta_1$ for the relative density and $L_1=\mu_{E_1,V}$ for the
density normalized to mean one. Since the first selection cost was
$p^{-d_1s}e^{-(t+3)s}$, we have
\begin{equation}\label{reldens}
 \beta_1\ge p^{-d_1}e^{-(t+3)s}\ge p^{-d_1}e^{-Ca},
                     \qquad L_1\le e^{Ca}\nu_* .
\end{equation}
Restrict $E_2$ to one coset of $V$ of relative density
$\beta_2\ge\frac12 e^{-(12P+3)s}\ge e^{-Cw}$ and bad fraction at most
$2\eta$. Cosets below half its original density carry at most half
the points, so averaging on the others suffices. Continue to call the
result $E_2$. Both ambient densities are at least $e^{-C'w}$ since
$j_0\le ds=O(w)$.

For a coefficient space $S$ of dimension $j>0$ the restricted rank obeys
\begin{equation}\label{rankloss}
 r_V(S)\ge C_R w j-(j+1)j_0\ge (C_R/2)w j.
\end{equation}
Indeed the map preceding \eqref{strong} loses at most $j_0$ dimensions
in its domain and at most $jj_0$ on projection to $j$ copies of $V^*$.
Translation does not change this map.

\step{The Fourier sum}
Write $L'_i=\mu_{E_i}$ in ambient coordinates. We will show
\begin{align}
 \sum_\xi|\widehat H_1(\xi)|^2|\widehat{L'_2}(\xi)|^2
       &\le e^{O(t)},\label{firstcross}\\
 \sum_\xi|\widehat U(\xi)|^2|\widehat{L'_1}(\xi)|^2
       &\le e^{O(a)}.\label{secondcross}
\end{align}
In \eqref{firstcross} the terms with $|\widehat{L'_2}|<e^{-C_0w}$
cost at most $e^{-2C_0w}p^{2d}e^{2t}$. There are at most $e^{O(w)}$
remaining by Parseval. Bound $|\widehat{L'_2}|$ by one and apply the
Gram estimate \eqref{gram} to $\check\nu_1\check f_*$ on this list.
Here and below choose $C_0$ large, then $C_R$ large enough for all
lists of the indicated sizes.

For \eqref{secondcross} group by $\theta=\xi|_V$. Fix one extension
$\xi_0$ and set $B_\theta=\sum_{\xi|_V=\theta}|\widehat U(\xi)|^2$.
The lifts differ by characters of the quotient. Parseval there gives
\begin{equation}\label{fibre}
 B_\theta
   =\E_{L}\left|\E_{x\in L} U(x)\ph(-\xi_0(x))\right|^2
   \le \E_L(\E_{x\in L}U(x))^2\le e^a ,
\end{equation}
where $L$ runs uniformly over cosets of $V$. The last step uses
\eqref{spread}, $j_0\le ds$, nonnegativity and $\E U=1$.
Also $\sum_\theta B_\theta=v^{-1}\le e^{12P}$.
On the whole fibre $|\widehat{L'_1}(\xi)|=|\widehat{L_1}(\theta)|$.
Terms with the latter below $e^{-C_0w}$ thus cost at most
$e^{12P-2C_0w}$. There are at most $e^{O(w)}$ remaining $\theta$ by
\eqref{reldens}. Write $L_1=\nu_* g$ with $0\le g\le e^{Ca}$.
Equations~\eqref{gram} and \eqref{rankloss} bound the sum of the squared
coefficients of $L_1$ on this list by $2\E\nu_* g^2\le2e^{Ca}$.
This proves \eqref{secondcross}. Cauchy--Schwarz now gives
\begin{equation}\label{fouriercost}
 \sum_\xi|\widehat H_1(\xi)\widehat U(\xi)
              \widehat{L'_1}(\xi)\widehat{L'_2}(\xi)|\le e^{C_1 a}.
\end{equation}

\step{Entropy after the first step}
Start $Z_0$ uniformly on $E_1$ and use the walk of Section~\ref{walk}
with samples from $E_2$, interchanging the roles of the two sets there.
Write $Y_j,Y'_j$ for the sample and resample at step $j$ and $U_j$
for their common displacement, so $Z_{j+1}=Z_j+U_j$. Here $Y_j$ is a
tuple, distinct from the set of shifts $Y$. For
$\phi(z)=\Pr_{y\in E_2}(A(y-z)\ge(1-\eta)\sigma)$,
the one-step error in $\E\phi$ is at most
$\sqrt{I(Z_{j+1};Y'_j)/(2m_j)}$ for sample size $m_j$.
This uses the negative of the difference set in \eqref{walkerror}.

Take $m_0=\lceil C_2 a\rceil$. We claim
\begin{equation}\label{firstentropy}
              H(Z_1\mid Y'_0)\ge\log |V|-C_3 a
\end{equation}
with $C_3$ independent of $C_2$ once $C_R$ is large enough.
Let $J(u)$ be $d_1$ minus the rank of the derivative forms
$B_Q(u,\cdot)|_V$ for $u\in V$. For every $j\ge1$,
\begin{equation}\label{tail}
 \Pr_{u\in V}(J(u)\ge j)\le p^{d_1 j-(C_R/2)w j},\qquad
 (L_1\circ L_1)(u)\le2e^{2Ca}p^{J(u)} .
\end{equation}
For the probability, a fixed $j$-space $S$ of relations
places $u$ in the kernel of the map defining $r_V(S)$, of relative
size $p^{-r_V(S)}$. Take a union over at most $p^{d_1j}$ such spaces
and use \eqref{rankloss}. For the pointwise bound use
\eqref{reldens}. Subtracting two cell equations at distance $u$ gives
$d_1-J(u)$ independent affine conditions, or inconsistency. In the
consistent case the surviving system has mean weight at most two on
this section by \eqref{gauss} and \eqref{rankloss}. The factor is thus
at most $2p^{d_1}p^{-(d_1-J(u))}$ before the two density costs.

Given the \emph{whole} tuple $Y'_0$, the possible first entries of
$Y_0$ form a fibre of size $h_1$ determined by the differences. Hence
$U_0$ is conditionally uniform on a reflected translate of that fibre.
For a conditionally independent copy $\widetilde U_0$ the point
probabilities of $U_0-\widetilde U_0$ are at most $1/h_1$. Each
difference list has probability $h_1/|E_2|^{m_0}$. There are at most
$|V|^{m_0-1}$ lists, so
\[
             \E(|V|/h_1)\le\beta_2^{-m_0}\le e^{Cw m_0}.
\]
Split at deficiency $a$. Using this density bound only on the tail gives
\begin{align}
 \E p^{J(U_0-\widetilde U_0)}
 &\le p^{\lceil a\rceil}
    + e^{Cw m_0}\sum_{j>a}p^{(1+d_1)j-(C_R/2)wj}
   \le p^{\lceil a\rceil}+1. \label{tailcost}
\end{align}
In fact $m_0\le(C_2+1)a$. Write $B=C(C_2+1)/\log p$. For $j>a$
and $C_R/2\ge B+4$ the base-$p$ exponent of each term including
the prefactor is at most
\[
 Bwa+(1+d_1)j-(C_R/2)wj\le -2wj ,
\]
since $1+d_1\le2w$. The resulting geometric sum is less than one.
Below the cutoff we only used that the probability is at most one.

The conditional collision probability of $Z_1$, multiplied by $|V|$
and averaged over $Y'_0$, equals
$\E(L_1\circ L_1)(U_0-\widetilde U_0)$ by using two independent
initial draws. Equations~\eqref{tail}--\eqref{tailcost} bound this by
$2e^{2Ca}(p^{\lceil a\rceil}+1)$. Shannon entropy dominates negative
log collision probability, so Jensen gives \eqref{firstentropy} with
the promised independence.

\step{Later steps}
Take $l=\lceil C_4 a\rceil$ further steps with $2^{-l}e^{C_1 a}\le\eta$,
each of size $m=\lceil C_5 l a\rceil$. At each later step, conditioning
on both tuples leaves a translate of the preceding position. Thus
\[
 \sum_{j=0}^l I(Z_{j+1};Y'_j)
 \le H(Z_{l+1})-H(Z_1\mid Y'_0)\le C_3 a .
\]
By Cauchy--Schwarz on the later steps the total change in $\E\phi$
is at most
$\sqrt{C_3 a/(2m_0)}+\sqrt{l C_3 a/(2m)}\le2\eta$
for large $C_2,C_5$. The initial good fraction was at least $1-2\eta$, so the final fraction is at least $1-4\eta$.
For $y$ uniform on $E_2$ independently, nonnegativity now gives
$\E A(y-Z_{l+1})\ge(1-5\eta)\sigma$.

For the later displacement law $\pi$ let $W$ be the span in $V^*$ of
characters with $\widehat\pi\ge1/2$. By \eqref{walkdim},
$\dim W\ll m\log(1/\beta_2)\ll a^2 w$. Add an independent uniform
displacement from $W^\perp$ inside $V$. In the ambient Fourier expansion
this removes precisely the terms with $\xi|_V\notin W$. Their later
multiplier is at most $2^{-l}$, since $\widehat\pi$ is nonnegative.
The first multiplier has modulus at most one. Thus \eqref{fouriercost}
bounds the loss by $\eta$. Writing $D_0$ for the sum of all displacements,
including the last one, we have for independent uniform
$x\in E_1$, $y\in E_2$ drawn independently of $D_0$,
\[
                   \E A(y-x-D_0)\ge(1-6\eta)\sigma .
\]

\step{The test}
Set $Z(u)=\E U(u+y-x-D_0)$. Since $A=\check F\circ U$,
\[
 \E_u\check F(u)Z(u)=\E_{x,y,D_0} A(y-x-D_0)\ge(1-6\eta)\sigma .
\] Its mean is one and its cap is $v^{-1}$. The
spectrum lies in the inverse image of $W$, of dimension
$j_0+\dim W\ll a^2 w$. For its Fourier norm use
$|\widehat U|\le1$, the two ambient set densities and Parseval to get
\[
 \|\widehat Z\|_1
       \le\sum_\xi|\widehat{L'_1}(\xi)\widehat{L'_2}(\xi)|
       \le\|L'_1\|_2\|L'_2\|_2\le e^{O(w)} .
\]
Consequently \eqref{gauss} gives $|\E\check\nu_1 Z-1|\le\eps_0$.
All density constants, $C_1$ and $C_3$ can be fixed after $C_s$ and
before $C_2,C_4,C_5$. Choose $C_R$ only after these sample sizes
are fixed. This completes the proof.
\end{proof}

\clearpage
\section{Detecting characters after translation}\label{detect}
On a common vector space consider two cells with systems $P,P'$ of length $D$, the same homogeneous parts $Q$, rank $R$ and weights $\nu,\nu'$ scaled by $\rh=p^D$. Write $e(\xi x)=\ph(\xi(x))$ for a character. For fixed $v$ on the second cell put
\[
 X_v(u)=\E_h\max_\xi|\E_x\nu(x)u(x)\nu'(x+h)v(x+h)e(\xi x)|.
\]
It is a seminorm bounded by $2\|v\|_\infty\E\nu|u|$ when $\E\nu'\le2$. Our $U^3$ norm uses uniform averages, equivalently
\[
 \|w\|_{U^3}^8=\E_t\sum_\xi|\widehat{b_t}(\xi)|^4,\qquad
 b_t(x)=w(x)\overline{w(x+t)}.
\]

\step{Detection}
For $|u|\le1$, $a\ge2$, $R\ge C(1+D+a)$ we claim
\begin{equation}\label{det}
 X_v(u)\le 2\|v\|_\infty(\rh^{-1/8}\|\nu u\|_{U^3}+e^{-a}).
\end{equation}
Choose a maximizing frequency and phase for each $h$. Apply Cauchy--Schwarz in $y=x+h$ with weight $\nu'(y)$. Putting $t=h-k$ for the two shift copies gives, with $w=\nu u$,
\[
 X_v(u)^2\le2\|v\|_\infty^2\E_{t,h}\max_\xi
 |\E_x b_t(x)\nu'(x+h)e(\xi x)|.
\]
Put $\eta=e^{-3a}/10$. For fixed $t$ take $S_t=\{\xi:|\widehat b_t(\xi)|\ge\eta/\rh\}$, of size at most $\rh^6\eta^{-2}$ by Parseval. On the first cell the factor $\nu'(x+h)$ is
$\sum_\lambda\ph(\lambda\cdot(P'(x+h)-P(x)))$.
Its linear parts are $N_\lambda(h)=B_{\lambda\cdot Q}(h,\cdot)+\lambda\cdot(\ell'-\ell)$, affine in $h$ with rank at least $R$ for nonzero $\lambda$. Outside at most $\rh(1+|S_t|^2)p^{-R}$ of $h$ all nonzero labels avoid $(S_t-S_t)\cup\{0\}$. At most one of the resulting $\rh$ coefficients is then in $S_t$, and the rest cost at most $\eta$. Bad shifts cost at most $\rh^3$ each.

Except for at most $\rh p^{-R}$ of $t$ the forms $B_Q(t,\cdot)$ are independent. On the support of $b_t$ the affine differences $P(x+t)-P(x)$ vanish, so every Fourier magnitude repeats $\rh$ times. Hence
\[
 \E_t\max_\xi|\widehat b_t(\xi)|
 \le\rh^{-1/4}\Big(\E_t\sum_\xi|\widehat b_t(\xi)|^4\Big)^{1/4}
       +\rh^3p^{-R}.
\]
Taking $C$ sufficiently large proves \eqref{det}.

\step{Relative inverse theorem}
Under the same rank condition, increasing $C$ if necessary, we have
\begin{equation}\label{inverse}
 \rh^{-1/8}\|\nu u\|_{U^3}\ge e^{-a}
 \quad\Longrightarrow\quad
 \max_{\deg Q_0\le2}|\E\nu u\,\ph(Q_0)|\ge e^{-O_p(a)}.
\end{equation}
For $D>0$ we use Prendiville \cite[Theorem 1.2]{Pr}.
The input we need says that for a function bounded by $1_C$, a
$U^3$ norm greater than $\delta\|1_C\|_{U^3}$ gives either rank
$O_p(D+\log(2/\delta))$ or a quadratic correlation of magnitude at
least $\delta^{O_p(1)}|C|$ in sum notation. The normalizations of the
norm cancel in the ratio. Apply this to $1_Cu$.

Seven vertex equations force the eighth on a $3$-cube. Their labels on vertices of weight at most two give independent rows on the functions $1,s_i,s_i s_j$ for $i<j$, by successive differences. In the phase expansion a nonzero label tuple therefore gives a nonzero combination of the original homogeneous matrices in at least one block of the cube quadratic. Its rank is at least $R$. Thus $\|1_C\|_{U^3}^8=\rh^{-7}+O(p^{-R/2})$. The hypothesis in \eqref{inverse} gives
$\|1_Cu\|_{U^3}\ge \rh^{-7/8} e^{-a}$. Thus the ratio of norms exceeds
$\delta=e^{-a}/4$ and the rank excludes the low-rank alternative. Divide its correlation sum by the ambient order and multiply by $\rh$, using $\E\nu=1+O(\rh p^{-R/2})$. For $D=0$ use Gowers, Green, Manners and Tao \cite[Corollary 1.2]{GGMT} with the strict threshold $e^{-a}/2$.

\step{Approximation}
For $|b|\le M$, $|v|\le K$ on the respective cells, $M,K\ge1$ and $0<\eta<1$, we may approximate $b$ to error $\eta$ in $X_v$ by a sum of quadratic phases of length and coefficient $\ell^1$ norm each at most $(2MK/\eta)^{O_p(1)}$. It suffices that $R\ge C(1+D+\log(2MK/\eta))$.

Work on the support of $\nu$. If approximation of coefficient cost
$R_0$ and error $\eta/2$ fails, separate $b$ from the sum of the
compact absolute convex hull of the phases scaled by $R_0$ and the
closed seminorm ball of radius $\eta/2$. In the pairing weighted by $\nu$ this gives a functional $\psi$ with
\[
 \operatorname{Re}\E\nu b\overline\psi>1
 =R_0\max_{Q_0}|\E\nu\ph(Q_0)\overline\psi|+(\eta/2)X_v^*(\psi),
\]
where the dual seminorm is the supremum over the unit ball. Point tests give $\|\psi\|_\infty\le4K/\eta$, and Cauchy--Schwarz gives $\|\psi\|_{2,\nu}>1/(2M)$. Since $X_v^*(\psi)\le 2/\eta$, testing $\psi$ against itself
yields $X_v(\psi)>\eta/(8M^2)$. Thus $u=\psi\eta/(4K)$ has modulus
at most one and $X_v(u)>\eta^2/(32M^2K)$. Take $a$ a large multiple of
$\log(2MK/\eta)$. Now \eqref{det} forces the hypothesis of
\eqref{inverse}, contradicting the display for a sufficiently large
polynomial choice of $R_0$.

To bound the length, represent the approximant as $R_0$ times an expectation of phased atoms of modulus at most one, allowing the zero atom. The expected squared weighted $L^2$ error of an empirical average with $m$ samples is at most $2R_0^2/m$. The elementary bound on $X_v$ now gives the assertion.

\step{Recovery}
Suppose $s\ge2$ and fix both inputs $u,v$, bounded by $e^{O(s)}$,
before drawing $h$. Assume $R\ge C(1+D+s)$ with $C$ sufficiently
large in terms of $p$ and the cap constants. Approximate $u$ in $X_v$, then $v$ in the reverse seminorm against the first approximant, with errors $e^{-3s}/100$. Translation of a character contributes a scalar of modulus one, so by Markov, except on at most $e^{-s}/4$ of shifts the product approximation incurs error at most $e^{-2s}/8$ simultaneously in every character correlation. The phase lists and their coefficient sums have size $e^{O(s)}$. Thus for every $\xi$ with
\begin{equation}\label{sig}
 |\E_x\nu(x)u(x)\nu'(x+h)v(x+h)e(\xi x)|>e^{-2s}/4
\end{equation}
some pair $Q_i,R_j$ from the fixed lists satisfies
\[
 |\E_x\nu(x)\nu'(x+h)\ph(Q_i(x)+R_j(x+h)+\xi(x))|\ge e^{-C_4s}.
\]
Expand both cell weights. The possible homogeneous matrices are those of $Q_i+R_j+\lambda\cdot P$, where $\lambda$ is the sum of the two labels. At most one has rank below $R/3$ by the rank triangle inequality. All other terms together cost at most $\rh^2p^{-R/6}$. For the one remaining label, summing over the other free label gives the normalized affine-section average of
\begin{equation}\label{phase}
                  \ph(Q_i(x)+R_j(x+h)+\lambda\cdot P(x)+\xi(x))
\end{equation}
on $\{x:P'(x+h)-P(x)=0\}$ provided the difference normals are independent. By Gauss the restricted matrix has rank at most $C_5s$, hence the ambient matrix has rank at most $C_5s+2D$.

Screen all pairs in advance by the ambient bound $C_5s+2D$.
The matrices and their row spaces depend only on the pair and the
unique low-rank label sum, independently of $h$ and $\xi$.
For each such pair, dependence of the normals or a nontrivial
intersection of their span with the row space requires some
$N_\lambda(h)$ with nonzero label in that space. Its probability
after the union over labels is at most $\rh p^{C_5s+2D-R}$. Including dependence even for an empty list of pairs and summing costs at most $e^{-s}/4$ more shifts for $R\ge C(1+D+s)$.

\newpage
\noindent Outside these exceptions the row coordinates remain independent
on the direction of the section. The coordinate map is still
surjective there, so the bilinear form in these coordinates retains
its full rank. Thus each pair witnessing \eqref{sig} has ambient rank
at most $C_5s$. We may discard all pairs above this last cutoff. Translating by vectors of this direction killing the row coordinates shows that the linear part of \eqref{phase} must lie in the sum of the row space and the normal span, since the average is nonzero. On the joint support the normal coordinates are fixed and $\lambda\cdot P=0$. Thus the character is determined by $Q_i(x),R_j(x+h)$ and $O(s)$ fixed first-variable row coordinates.

Fix a basis $L$ of the row space for each remaining pair. On the joint support we have
\[
 \xi(x)=\Psi_{h,\xi}(Lx)-Q_i(x)-R_j(x+h)
\]
for some quadratic polynomial $\Psi_{h,\xi}$, by \eqref{phase} and the
linear-part condition. Thus the map to values can be fixed in advance
even though the function of those values depends on the shift. Lemma~\ref{pair} places no matching
condition on the enlarged lists.

\section{A simultaneous shift estimate}\label{shift}
Assume from now on that every increment \eqref{gain} fails. Work on two fixed parallel sections of codimension at most $Dq$ with the old equations in common coordinates. The weights $\nu,\nu'$ have matching homogeneous parts, possibly after translation. The input $f$ is a restriction of $\mu$ in the first coordinates, or the constant one. A multiplier $J_*$ on the second section satisfies $0\le J_*\le e^{O(tq)}$. Both are fixed before the residual shift $y$ is drawn. Put
\[
                         T=C_Tt^2,\qquad s=C_st^3.
\]
Take $C_T$ so large that $J_*\le e^T$, $T\ge b,t$, $g_0\lambda_b\le e^{T/4}$ and $qe^{-T}<c_\delta e^{-qt}$ in every application of Lemma~\ref{positive}. Take $C_s$ sufficiently large after this, with $s\ge10T$ and the Fourier norm in \eqref{pos} at most $e^s$.

\begin{lemma}\label{sim}
Fix a small constant $\epsilon>0$. For each level, outside a set of shifts of proportion at most $e^{-s}$, simultaneously for all tests $0\le U_0\le1$ with $\sd U_0\le M_b$ and $\|\widehat U_0\|_1\le e^s$,
\begin{equation}\label{shifted}
 \E_x\nu(x)[f(x)-(1+\epsilon)g_0\lambda_b^2]\,
       \nu'(x+y)J_*(x+y)U_0(x)\le e^{-T}.
\end{equation}
\end{lemma}

\begin{proof}
The case $f=1$ is immediate. Apply Section~\ref{detect} with $u=f-(1+\epsilon)g_0\lambda_b^2$ and $v=J_*$. The rank condition holds by \eqref{invariant} even after losing $2Dq$. Outside the two exceptions of total proportion at most $e^{-s}/2$ the difference normals are independent, so
\begin{equation}\label{jointmass}
                   \E_x\nu(x)\nu'(x+y)\le 2
\end{equation}
by \eqref{gauss} on their affine section of codimension $D$.

Suppose \eqref{shifted} fails on more than $e^{-s}$ of shifts. There is a set $Y_0$ of nonexceptional violating shifts of density $\beta_0\ge e^{-s}/2$. Assign each such shift one witness. Project it onto the span of the frequencies in its support satisfying \eqref{sig}, with the sign convention for the Fourier expansion $U_0(x)=\sum_\xi\widehat U_0(\xi)e(\xi x)$. This conditional expectation preserves the interval $[0,1]$ and costs at most $e^{-s}/4$ in the integral by the Fourier norm. Choose a basis of at most $M_b$ significant frequencies and assign one ordered sequence of the corresponding pairs of phases and their row coordinates, allowing the empty sequence.

On the joint support the projection is constant on each product of value cells of this sequence, with constants that may depend on $y$. A single pair has $e^{O(s)}$ possibilities and records two field
values and $O(s)$ row values. The choices of sequences and values
therefore number at most $\exp(O(s(M_b+1)))$. There is no need to
record the frequencies themselves or the functions $\Psi_{y,\xi}$.

\step{Cells for a fixed sequence}
Set
\[
                         P=C_X t^9 b r_b
\]
with $C_X$ large enough that the count is at most $e^P$,
$P\ge10(s+T+(D+M_b)\log p)$ and the number of row values is at most $P$.

For each choice let $B,C'$ be its value cells intersected with the two old cells. Let $Y$ consist of shifts assigned to this sequence for which the integral on this pair, omitting $U_0$, is positive. Put
\[
 f_*=\frac{f}{g_0\lambda_b},\qquad H=e^{-T}J_*,
 \qquad \Lambda=(1+\epsilon)\lambda_b\ge e^{\kappa b}
\]
with fixed $\kappa>0$ including the bottom. Here $0\le f_*\le e^t$ since $\alpha\ge\alpha_0$. The integral on the pair averaged over $y$ with $1_Y$ is the left side of \eqref{comp} times $\rh^2g_0\lambda_b e^T$, via $z=x+y$.

\step{Checking the cost}
The two lengths are bounded by $d=D+M_b\ll t^7 L_t$ and the number of
row coordinates is $h=O(sM_b)$. We have used $b r_b\ll t$ here.
The parameter $P$ above covers both $O(s(M_b+1))$ and $T+d$ by
increasing $C_X$. The $s$ used for recovery in this section is separate
from the local sample size of Section~\ref{compare}.
Substitution in \eqref{localcost} gives
\begin{align}
 k&\ll t^2/b,& a&\ll t^3/b,& w&\ll t^{11}r_b,\nonumber\\
 dw&\ll t^{18} L_t r_b,& a^2 w&\ll t^{17}r_b/b^2,&
 K&\ll t^{18} L_t b . \label{fees}
\end{align}
Indeed $r_b\le b$, $b\ge1$ and $h\ll t^9 b r_b\ll t^{10}$.
The ceiling in $k$ is harmless because $b\le T$.

For an affine test in \eqref{hyp} extend its forms, the row coordinates
and the new phase equations by affine projection to the ambient space.
Include the first section itself, of codimension $c\le Dq$. This uses
at most $M_b$ new quadratics, since the old ones are already in $\nu$,
and at most $K+h+c$ affine equations. The case $f=1$ was disposed of
above, so the first input here is the restriction of $\mu$.
Writing $S$ for this intersection of new conditions, the exact
conversion between the section average and the ambient score is
\[
 \E_{\rm section}1_B(f_*-1)1_V
 =\frac{p^c}{\rh g_0\lambda_b}\,\E_{\rm ambient}\nu(\mu-g_0\lambda_b)1_S.
\]
Taking
$J_b\ge K+h+(1+\log p)Dq$ suffices to bound it by $e^{-K}$.
This is possible by \eqref{fees} and $Dq\ll t^8 L_t$.

\step{Summing the comparisons}
Drop negative cell integrals and bound the remaining projected test values by one. For each shift only its assigned sequence contributes, and all products of values for that sequence partition the joint support. Thus by \eqref{jointmass},
\[
 \sum_{\text{sequences and values}}\Pr(\Omega)\le2\rh^{-2}\beta_0 .
\]
Summing \eqref{comp} and using the violation and projection loss gives
\[
 \tfrac12 e^{-T}\beta_0
 \le\rh^2 g_0\lambda_b e^T
       (2\rh^{-2}e^{-4T}\beta_0+e^{-3P}),
\]
which is impossible. After division by $e^{-T}\beta_0$, the first
term is at most $2e^{-7T/4}$. The second is at most
$2\exp(2D\log p+9T/4+s-3P)$, using $\beta_0\ge e^{-s}/2$.
Assigning one sequence per shift keeps the first error independent
of the number of sequences.
\end{proof}

\clearpage
\section{The doubled grid}\label{grid}
For an even $q\asymp t$ as above, set $z_1=h_1=0$ and take all other $z_i,h_j,u,u'$ independent uniform in the current ambient space. Let $F_{ij}$ be $\mu$ or $1$, in any fixed pattern.

\begin{lemma}\label{gr}
For any fixed $\delta_3>0$, with the constants in Proposition~\ref{inc} chosen accordingly, failure of every increment implies
\begin{equation}\label{gridbound}
 \rh^{q^2+2q-1}\E\prod_{i,j=1}^q
     (1_C F_{ij})(u+z_i+h_j)(1_C F_{ij})(u'+z_i+h_j)
            \le (1+\delta_3)^{2q^2}.
\end{equation}
\end{lemma}
\begin{proof}
The equations $P(x+z_i)-P(x)=0$ for $i>1$ define an affine section $V_z$ of codimension $D(q-1)$ except for at most $\rh^{q-1}p^{-R}$ of the shifts. Any dependence imposes a high-rank linear condition on an independent shift. The exceptional contribution is negligible even at the cap $\rh^{q^2+2q-1}e^{2tq^2}$ by \eqref{invariant}. For independent normals the grid requires $u,u'\in V_z$ and all $h_j$ in its direction, of joint probability $\rh^{-(q^2-1)}$. The exponent $q^2-1$ is $(q+1)(q-1)$, from the two origins and
$q-1$ free column shifts. This leaves $2q$ powers of $\rh$.
The remaining constraints are $u+h_j,u'+h_j\in C$. The normalized integral for fixed $z$ becomes
\[
    \E\prod_j H_j(u+h_j)H_j(u'+h_j),\qquad
       H_j(x)=\nu(x)\prod_i F_{ij}(x+z_i)\quad (x\in V_z).
\]
Conditional on $u'-u$, the points $u+h_j$ are independent uniform on the section. H\"older bounds this integral by $\prod_j\|H_j\circ H_j\|_q$.

Write $z_i=y_i-y_1$ with independent uniform $y_i$. For each $b$ put $m_b=(1+\epsilon)g_0\lambda_b^2$. Compare
\[
         \prod_i (\nu F_{ij})(x+y_i)
   \qquad\text{with}\qquad
         m_b^q\prod_i\nu(x+y_i)
\]
by telescoping, multiplying throughout by a test of Lemma~\ref{sim}. More explicitly, the term at $a$ before multiplication by the test is
\[
 (\nu(F_{aj}-m_b))(x+y_a)
 \prod_{i<a}(\nu F_{ij})(x+y_i)
 \prod_{i>a}m_b\nu(x+y_i).
\]
Fix the shifts other than $y_a$. The product of their factors vanishes unless all other $P(x+y_i)$ agree. This defines a section of codimension $D(q-2)$ when the corresponding normals are independent, as they must be if the full list is independent. If these partial normals fail independence we need no estimate for this term, since the entire grid then belongs to the exceptional case already bounded. The probability of the section cancels $q-2$ of the $q-1$ other factors $\rh$. After this cancellation the other factors give $\nu' J_*$ for one old system, with $J_*\le e^{O(tq)}$.

Write this section as $x_0+V$. Condition $y_a$ only on a coset
$y_0+V$ and write $y_a=y_0+v$. In the first factor take coordinates
$w=x-x_0+v$ on $x_0+y_0+V$. The other variable has coordinate
$w-v$ on $x_0+V$. The systems have matching homogeneous parts and
the residual shift $-v$ is uniform on $V$. Both inputs are fixed
given the coset. Apply Lemma~\ref{sim} before conditioning on independence of the full list. The conclusion holds for tests depending on all shifts. In particular any test on $V_z$ can be translated and extended by affine projection to the ambient space, then restricted as needed, preserving its range and not increasing either Fourier bound.

\newpage
\noindent Translate by $y_1$ to return to $z$. The two products vanish off
$V_z$. On it they equal $\rh^{q-1}H_j$ and
$\rh^{q-1}m_b^q\nu$, so the section probability cancels the extra
factor exactly. Divide by $((1+\epsilon)g_0)^q$ and write
$F=H_j/((1+\epsilon)g_0)^q$. For every test in Lemma~\ref{positive} at each level,
\[
                \E_{V_z}(F-\lambda_b^{2q}\nu)U_0\le qe^{-T}.
\]
Here $0\le F\le e^{qt}\nu$, and the rank loss on $V_z$ is at most
$2D(q-1)$. Since $D\ll t^7 L_t$, $L_t\le t$ and $q\asymp t$,
\[
  Dq+t^{10}+(1+D+t^3)t^4+(D+t)q^2\ll t^{12}.
\]
Thus \eqref{invariant} supplies the rank in Lemma~\ref{positive}
as well as in the detection argument. By the choice of $T$ this implies
$\|F\circ F\|_q\le1+\delta$. This holds simultaneously outside a proportion $O(q^2\log(2t)e^{-s})$ of shifts, apart from the dependent normals. The conclusion after translation depends only on $z$. We used a union bound over $i,j,b$ for a single fixed pattern.

Even a failed comparison with independent normals contributes at most $e^{2tq^2}2^q$, since $\|\nu\circ\nu\|_q\le2$ on the section by the derivative estimate in Lemma~\ref{positive}. Its contribution after averaging is arbitrarily small by choice of $C_s$. The good contribution is at most $((1+\epsilon)g_0)^{2q^2}(1+\delta)^q$. Choose $\epsilon,\xi,\delta$ sufficiently small relative to $\delta_3$ to give \eqref{gridbound}.
\end{proof}

\section{Counting the four points}\label{line}
\begin{proof}[Proof of Proposition~\ref{inc}]
Continue to assume all increments fail. Use the normalized line weight
\[
 \mathcal L(x,d)=\rh^3 1_{\{P(x)=0,\ Q(d)=0,\ B_Q(x,d)+\ell(d)=0\}}.
\]
These are the coefficient equations for $P$ to vanish on the line, invariant under invertible affine reparametrization of the slopes. We show
\begin{equation}\label{linecount}
                \E_{x,d}\mathcal L(x,d)\prod_{i=1}^4\mu(x+a_i d)
                           \ge 1/2 .
\end{equation}
Keep the weight fixed for all subcounts, replacing any omitted factor by one. With at most two factors the average is arbitrarily close to one. Indeed change to two independent point variables $x,y$ at distinct slopes including the present ones. The weight becomes $\nu(x)\nu(y)\rh1_{Q(y-x)=0}$. Remove nonconstant characters of the last condition by the bilinear bound at cost at most $\rh^3e^{2t}p^{-R/2}$. The remaining factors have weighted means $\E\nu\mu=\E\nu=1+O(\rh p^{-R/2})$.

For three or four factors seek an error at most $\tau$ from one, requiring error at most $\tau/18$ for all proper subcounts, with final $\tau=1/2$. Thus only two fixed tolerances are needed. Keep two present slopes for the last two factors and send the remaining slopes to $0,1$. Write the last slopes as $a,b$ and let $f_0,f_1$ be $\mu$ or one. If the error target fails, use the kernels and tolerances of
\cite[Appendix D]{OA}. Replace the last two factors by one of
\[
              K(v,w)=vw,\qquad K(v,w)=(3+3v+3w-vw)/8.
\]
For a surplus use the first kernel, for a deficit the second. The
resulting average $J_0$ exceeds $1+\tau/16$. In the
deficit case the three proper subcounts have coefficients summing to
$9/8$, so the excess is strictly above
$(\tau-9\tau/18)/8=\tau/16$. With $r=1,1/4$ respectively, these kernels are the expectations over
a uniform sign $\sigma$ of
\[
 [1+(r+\sqrt{r(1-r)}\,\sigma)(v-1)]
 [1+(r-\sqrt{r(1-r)}\,\sigma)(w-1)].
\]
Two copies on the same side with shared sign give $1-r+rvv'$ on averaging.

Apply weighted H\"older of even order $q$ first with weight $\nu f_0$ at $x$, then with the $q$ weights $\nu f_1$ at $y_i=x+d_i$. Put $K_i=K(\mu((1-a)x+ay_i),\mu((1-b)x+by_i))$ and
\[
 J_1=\E_{x,\mathbf y}\nu(x)\prod_i\big[\nu(y_i)f_1(y_i)\rh1_{Q(y_i-x)=0}K_i\big].
\]
Even powers permit signed averages, with the outer weights nonnegative.
In the first application the surviving $f_0$ outside the power is at
most $e^t$. In the second the product of the $q$ surviving $f_1$ is
at most $e^{tq}$. In both cases $\E\nu f_i=\E\nu$. Using the caps after each application gives
\[
 |J_0|\le(\E\nu)^{1-1/q}e^{t/q}J_1^{1/q},\qquad
 |J_1|\le(\E\nu)^{q(1-1/q)}e^t J_2^{1/q}.
\]
Here $J_2$ is the average over independent $x_j,y_i$, multiplied by $\rh^{q^2+2q}$ and the indicator of
\[
        P(x_j)=P(y_i)=Q(y_i-x_j)=0\qquad\text{for every }i,j,
\]
of the product of the kernels at $(1-a)x_j+a y_i,(1-b)x_j+b y_i$, using $\mu$ on each point. Consequently
\begin{equation}\label{holder}
 |J_0|\le(\E\nu)^{2(1-1/q)}e^{2t/q}J_2^{1/q^2}.
\end{equation}

Put $x=x_1,y=y_1,z_i=y_i-y,h_j=x_j-x$, $u=(1-a)x+ay$, $v=(1-b)x+by$. This is invertible since $a\ne b$. Equivalently the constraints become
\begin{align*}
 B_Q(z_i,h_j)&=0,\qquad Q(v-u)=0,\\
 P(u+a z_i+(1-a)h_j)&=P(v+b z_i+(1-b)h_j)=0 .
\end{align*}
In the forward direction difference the $Q(y_i-x_j)$ equations in both indices and use vanishing on every line. Conversely $P(x+s(y-x))$ is linear in $s$ by $Q(v-u)=0$ and vanishes at $a,b$. Its change on adding $s z_i$ is quadratic vanishing at $0,a,b$, and its change on adding $(1-s)h_j$ vanishes at $1,a,b$. The mixed change is zero by the bilinear conditions. Thus every line polynomial vanishes identically.

Use an independent shared sign for each kernel. For fixed shifts and signs the factors separate in $u,v$. Expand $\rh1_{Q(v-u)=0}$ and discard nonconstant characters by bilinear cancellation at cost at most
$\rh^{q^2+2q}(3e^t)^{2q^2}p^{-R/2}$.
In the constant term apply Cauchy--Schwarz in the shifts and signs with the mixed constraints as a common weight. Each square, normalized by $\rh^{q^2+2q-1}$, averages into a convex combination of \eqref{gridbound}, since the same-side kernel is $1-r+rvv'$. Indeed rescale the shifts by $a,1-a$ or $b,1-b$ respectively. The mixed constraints already follow by differencing the grid equations.
More explicitly, in the first square the four corners with indices
$(i,j),(1,j),(i,1),(1,1)$ give $a(1-a)B_Q(z_i,h_j)=0$, and likewise
with $b$ in the other square. Only the single factor $\rh$ from the
root equation $Q(v-u)=0$ has been removed. It follows that $J_2\le(1+\delta_3)^{2q^2}$ up to an arbitrarily small error.

For $\tau=1/36,1/2$ choose even $q\asymp t$ with $q/t$ large,
then $\delta_3>0$ small, so that
$e^{2t/q}(1+\delta_3)^2<1+\tau/32$. Take the rank constants large
enough to absorb the remaining errors. All errors involving rank have logarithmic prefactors $O_p((D+t)q^2)$ and fit \eqref{invariant}. Now \eqref{holder} contradicts $J_0>1+\tau/16$, proving \eqref{linecount}. In the absence of a nonconstant copy, its left side is at most $\rh^3 e^{4t}p^{-N}<1/2$. This proves the increment.
\end{proof}

\clearpage
\section{Quadratic constraints and counting}\label{consequences}
\begin{corollary}\label{fixed-fibre}
For $A,t$ and the slopes of Theorem~\ref{main}, let $u\ge t$. Prescribe
$m\le u^7\log(2u)$ affine quadratic polynomials on $\F_p^n$.
If $n>C'_p u^{19}\log(2u)$, there is a nonconstant copy in $A$ on
whose entire line every prescribed polynomial is constant.
In particular the step can be required to be a common zero of $m$
prescribed homogeneous quadratic forms.
\end{corollary}
\begin{proof}
Choose a nonempty joint fibre on which $A$ has relative density at least
$\alpha_0$. Run Section~\ref{budget} with $u$ in place of $t$, restoring
rank immediately. The argument only needs $2+\log(1/\alpha_0)\le u$,
for the cap on $\mu$ and the sum of the gains. The initial and added
equations together number $O(u^7\log(2u))$, and their total restoration
cost is $O(u^{19}\log(2u))$. Increase $C_D$ at the outset to cover the
initial list. Every retained cell stays in the chosen fibre, even when
an equation is dropped. If $A$ has no nonconstant copy in that fibre, iteration
forces density above one. A quadratic polynomial constant at four
distinct points of the line is constant everywhere on it. Its quadratic
coefficient on the line is its homogeneous part evaluated at the step.
\end{proof}

The choice $u=t$ keeps the dimension threshold of Theorem~\ref{main}
up to a constant. To cover the $t^{43/6}$ equations of version 1
\cite{V1}, one can instead take $u=t^{43/42}$. This costs
$O_p(t^{817/42}\log(2t))$ dimensions.

\begin{corollary}\label{count}
Let $A\subseteq\F_p^n$ have density $\alpha>0$, set $t=2+\log(1/\alpha)$
and take the four distinct slopes of Theorem~\ref{main}. For a sufficiently
large constant $C''_p$ put $m=\lceil C''_p t^{19}\log(2t)\rceil$.
When $n\ge m$ the number of ordered pairs $(x,d)$ with $d\ne0$ and
$x+a_i d\in A$ for all $i$ is at least
\begin{equation}\label{nonconstant}
                   \frac{\alpha}{2(p^m-1)}\,p^n(p^n-1).
\end{equation}
In every dimension, allowing $d=0$, we have
\[
 \Pr_{x,d\in\F_p^n}(x+a_i d\in A\text{ for all }i)
       \ge \exp\big(-O_p(t^{19}\log(2t))\big).
\]
\end{corollary}
\begin{proof}
Choose $C''_p$ so $m>C_p(t+\log 2)^{19}\log(2(t+\log 2))$.
A single choice works because $t+\log 2\le 3t/2$ and
$\log(2(t+\log 2))\le 2\log(2t)$ for $t\ge2$.
By Theorem~\ref{main} a copy-free set in dimension $m$ has density
below $\alpha/2$. For $n\ge m$ choose a uniform affine injection of
$\F_p^m$ into $\F_p^n$. The expected size of the pullback is
$\alpha p^m$. Deleting one point per ordered nonconstant copy leaves
a copy-free set. The pullback count is therefore at least the pullback size minus
$\alpha p^m/2$. Each potential ordered pair maps uniformly to one of
the $p^n(p^n-1)$ ambient pairs, by affine symmetry. If $N_A$ is the
ambient count, taking expectations gives
\[
   \frac{\alpha p^m}{2}
       \le p^m(p^m-1)\frac{N_A}{p^n(p^n-1)}.
\]
This proves \eqref{nonconstant}. Divide by $p^{2n}$
and use $1-p^{-n}\ge1-1/p$. For $n<m$ the constant copies alone have
normalized density $\alpha p^{-n}$. Both estimates give the stated bound.
\end{proof}

\clearpage
\phantomsection\addcontentsline{toc}{section}{Provenance and verification}
\section*{Provenance and verification}
This revision builds on the
\href{https://github.com/macklpgr/four-slope-bound/tree/v1}{first version}
\cite{V1} and a subsequent project note, \emph{A comparison after moving
the exceptional shifts} (21 December 2026). The note proposed the
comparison in Sections~\ref{compare}--\ref{smooth}, the shorter first
sample and the revised budget. The earlier argument used a second,
larger increment. The new comparison requires only \eqref{gain}.

The mathematics and writing were primarily AI-generated.
OpenAI Codex developed the earlier finite-field argument and, for
this revision, reviewed the proposed changes, integrated them and
prepared the checks. Mack Grenfell is the contributor and did not
personally verify the mathematics. No human authorship of the proofs,
human verification, peer review or priority is claimed.

The accompanying \texttt{Budget.lean} proves auxiliary inequalities
for the parameters, total cost, inversion and counting under stated
hypotheses. The finite checks in \texttt{verify.py} test selected
identities. The analytic estimates and Theorem~\ref{main} are proved
in writing. The relative and ordinary inverse theorems are used as
external results in Section~\ref{detect}.

\phantomsection
\end{document}